\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\OPTp}{\mathrm{OPT}_2}
\newcommand{\inc}{\mathrm{inc}}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}
\newcommand{\ga}{\gamma}
\definecolor{cbblue}{RGB}{0,114,178}
\definecolor{cborange}{RGB}{213,94,0}
\title{Deterministic list update with uniform swap cost:\\ competitive ratios $2+2\cos(2\pi/7)$ and $3.2297$}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the list update problem a list of items receives requests one after the other. A request to the item at position $\ell$ costs $\ell-1$, and the list may then be rearranged. We study the uniform cost model, in which every swap of two neighbouring items costs 1, also for the requested item. The previous best bound for deterministic online algorithms was a competitive ratio of $(23+\sqrt{17})/8\approx 3.3904$, and no deterministic algorithm has a ratio below 3 for lists of every length. For a fixed set of items we prove the following.

A rule with one marker per item has competitive ratio at most $2+2\cos(2\pi/7)<3.24698$.

A rule with two markers and one bit per item has competitive ratio at most $3.2297$.

Both bounds hold for every list length and every request sequence, without an additive constant, and also if a request at position $\ell$ costs $\ell$. In both proofs a fixed random mixture of a few actions meets the bound for every pair of items separately, with weights that do not depend on the pair, so one of the actions meets it for the whole list. The proof of the first bound is short. The second rests on 98 inequalities between rational numbers. Both theorems are formally proved in Lean 4 with Mathlib, without unproved assumptions.
\end{abstract}

\section{Introduction}

A linear list is searched from the front, so items that are requested often should stand near the front. The list update problem asks how to rearrange the list without knowing the future requests. It is one of the first problems studied by competitive analysis \cite{sleator}: the cost of an online algorithm is compared with the cost of an optimal plan that knows all requests in advance, and the worst quotient of the two is the competitive ratio.

In the standard model the requested item moves towards the front for free, and all other swaps cost 1. There, moving each requested item to the front has ratio 2, which is optimal if the length of the list is not bounded \cite{sleator}. Free swaps do not reflect the true cost of some implementations. In the \emph{uniform cost model} every swap of two neighbouring items costs 1, also for the requested item. Moving to the front then has ratio 4 \cite{esa}, and no deterministic algorithm has a ratio below 3 for lists of every length \cite{reingold}. The ratio 4 stood until a ratio of $(23+\sqrt{17})/8\approx 3.3904$ was obtained in \cite{esa}, for an algorithm that also handles insertions and deletions. Whether ratio 3 can be reached is open.

\paragraph{Results.} We consider deterministic algorithms for the uniform cost model on a fixed set of items. The optimal plan starts from the same list as the algorithm.

\begin{theorem}\label{thm:one}
The marker rule of Section \ref{sec:one} has cost at most $R\cdot\OPT$ for every list length and every request sequence, with
\[ R=2+2\cos\frac{2\pi}{7}<3.24698 . \]
\end{theorem}

\begin{theorem}\label{thm:two}
The rule with two markers and one bit per item of Section \ref{sec:two} has cost at most $3.2297\cdot\OPT$ for every list length and every request sequence.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & ratio & insertions, deletions\\
\midrule
Previous best bound \cite{esa} & $3.3904$ & covered\\
Theorem \ref{thm:one}, one marker per item & $3.24698$ & not covered\\
Theorem \ref{thm:two}, two markers and one bit per item & $3.2297$ & not covered\\
\midrule
Lower bound for deterministic algorithms \cite{reingold} & $3$ & \\
\bottomrule
\end{tabular}
\caption{Competitive ratios of deterministic algorithms in the uniform cost model.}
\end{table}

We charge $\ell-1$ for a request at position $\ell$. This is the harder of the two usual conventions for upper bounds:

\begin{corollary}
Both theorems hold with the same ratios if a request at position $\ell$ costs $\ell$.
\end{corollary}
\begin{proof}
With $T$ requests, the cost of every plan grows by $T$. If $C\le R\cdot\OPT$ with $R\ge 1$, then $C+T\le R(\OPT+T)$.
\end{proof}

\paragraph{Method.} Three ingredients are shared with \cite{esa}: the lower bound on $\OPT$ by a sum over pairs of items, which goes back to earlier work on list update (see \cite{anderson}), the use of the optimal costs of these pairs by the algorithm, and a marker that remembers for each item where the front of the list was at its last request. The algorithm in \cite{esa} chooses between a move to this marker and a move to the front. Our first rule chooses between a move to the marker and no move at all. The analysis is by a potential that is a sum over pairs. Its main step is the following. If the requested item stays with probability $1-p$ and moves to its marker with probability $p$, for a suitable constant $p$, then the expected cost plus the expected change of the potential is within the bound for \emph{each} pair. Since $p$ is the same for all pairs, the inequalities can be added, and the better one of the two actions is within the bound for the whole list. The random choice appears only in the proof. The rule computes the two sums and is deterministic. The second rule has the same structure with three actions for each value of the bit.

\section{Model and pairs of items}\label{sec:model}

A list is an order of a fixed finite set of items. A request to $x$ costs the number of items in front of $x$. After the request the algorithm may rearrange the list, at cost 1 for each swap of two neighbouring items. The least cost of going from one order to another is the number of pairs of items that the two orders arrange differently. An online algorithm chooses the new order from the requests made so far. $\OPT$ is the least cost of a plan that knows all requests and starts from the same list. It may also rearrange the list before the first request.

Hence every unit of cost belongs to exactly one pair of items: a request to $x$ costs 1 for each pair $\{x,y\}$ with $y$ in front of $x$, and a rearrangement costs 1 for each pair whose order changes. We call these the access cost and the swap cost of the pair.

For a pair $\{x,y\}$ let $W(xy)$ be the least cost of serving the requests to $x$ and $y$ made so far on the list of these two items, ending with $x$ in front of $y$. At the start $W$ is 0 for the starting order and 1 for the other one. A request to $x$ adds 1 to $W(yx)$, and then the larger of the two values is lowered to the smaller one plus 1 if it exceeds it. So $|W(xy)-W(yx)|\le 1$ at all times. The pair \emph{prefers} $x$ if $W(xy)<W(yx)$, and it is \emph{tied} if the two values are equal. A request to $x$ moves the preference one step towards $x$, from $y$ to tied or from tied to $x$, and has no effect on it if $x$ is preferred already. Let $\inc$ denote the growth of $\min(W(xy),W(yx))$ in a request. Then
\begin{equation}\label{eq:inc}
\inc=1\ \text{ if the other item was preferred before the request},\qquad \inc=0\ \text{ otherwise.}
\end{equation}
Let $\OPTp$ be the sum of the final values $\min(W(xy),W(yx))$ over all pairs.

\begin{lemma}[see \cite{anderson,esa}]\label{lem:pairs}
$\OPTp\le\OPT$.
\end{lemma}
\begin{proof}
Restrict an optimal plan to the two items of a pair. This serves the requests to the pair, at the access and swap cost of this pair, which is therefore at least $\min(W(xy),W(yx))$. Add over all pairs.
\end{proof}

\section{One marker per item}\label{sec:one}

\paragraph{The rule.} Every item $x$ owns a marker $m(x)$. Items and markers together form one ordered list, and markers cost nothing to pass or to move. At the start $m(x)$ stands directly in front of $x$. Let
\[ u=2\cos\frac{2\pi}{7}=1.24697\ldots,\qquad p=\frac1u=0.80193\ldots \]
On a request to $x$, count the items $y$ in front of $x$ as follows, with the preferences before the request:
\begin{itemize}
\item $N$ is the number of $y$ with $m(x)$ in front of $m(y)$;
\item $A$ is the number of $y$ with $m(y),m(x),y$ in this order whose pair with $x$ prefers $y$;
\item $B$ is the number of $y$ with $m(y),m(x),y$ in this order whose pair with $x$ is tied.
\end{itemize}
If $uN\ge(2+p)A+B$, move $x$ to the place of its marker. Otherwise leave $x$ where it is. In both cases put $m(x)$ at the front of the list afterwards.

The marker $m(x)$ stands where the front of the list was at the last request to $x$. So the rule weighs the items in front of $x$ that were not requested since then against those that were requested and stand behind this place. On the first request to $x$ no item stands between $m(x)$ and $x$, so $x$ keeps its place in the list.

\paragraph{States of a pair.} Fix a pair, let $f$ be its item in front and $b$ the other one. A marker $m(z)$ is always in front of $z$: this holds at the start, a request to $z$ puts $m(z)$ at the front, and other requests do not change the order of $z$ and $m(z)$. So the four objects have one of three orders (Figure \ref{fig:orders}):
\[ d:\ m(f)\,f\,m(b)\,b,\qquad o:\ m(f)\,m(b)\,f\,b,\qquad n:\ m(b)\,m(f)\,f\,b . \]
We write $\al$ if the pair prefers $f$, $\be$ if it is tied and $\ga$ if it prefers $b$. The state of the pair is the combination, for instance $\al d$, which is the state of every pair at the start. A request to a third item does not change the state.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.98cm,y=1cm,
 it/.style={circle,draw,thick,minimum size=5.6mm,inner sep=0pt,font=\small},
 mk/.style={rectangle,draw,thick,minimum height=5.6mm,inner sep=2pt,font=\scriptsize},
 F/.style={cbblue}, G/.style={cborange,densely dashed}]
\foreach \X/\nam/\pf/\pmf/\pb/\pmb in {0/d/2/1/4/3, 5.5/o/3/1/4/2, 11/n/3/2/4/1}{
 \begin{scope}[shift={(\X,0)}]
 \draw[gray] (0.45,0)--(4.55,0);
 \node[mk,F,fill=white] at (\pmf,0) {$m(f)$};
 \node[it,F,fill=white] at (\pf,0) {$f$};
 \node[mk,G,fill=white] at (\pmb,0) {$m(b)$};
 \node[it,G,fill=white] at (\pb,0) {$b$};
 \node at (2.5,-0.75) {order $\nam$};
 \end{scope}}
\end{tikzpicture}
\caption{The three orders of two items $f$, $b$ and their markers. The front of the list is on the left.}\label{fig:orders}
\end{figure}

\begin{lemma}\label{lem:trans}
Only the states $\al d,\al o,\be o,\be n,\ga n$ occur. They change as in Table \ref{tab:trans}.
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{@{}c@{\qquad}ccc@{\qquad\quad}ccc@{}}
\toprule
 & \multicolumn{3}{c}{request to $b$\qquad\mbox{}} & \multicolumn{3}{c}{request to $f$}\\
state & stay & move & $\inc$ & stay & move & $\inc$\\
\midrule
$\al d$ & $\be n$ & $\be n$ & 1 & $\al d$ & $\al d$ & 0\\
$\al o$ & $\be n$ & $\be o$, swapped & 1 & $\al o$ & $\al d$ & 0\\
$\be o$ & $\ga n$ & $\al o$, swapped & 0 & $\al o$ & $\al d$ & 0\\
$\be n$ & $\ga n$ & $\al d$, swapped & 0 & $\al o$ & $\al o$ & 0\\
$\ga n$ & $\ga n$ & $\al d$, swapped & 0 & $\be o$ & $\be o$ & 1\\
\bottomrule
\end{tabular}
\caption{States of a pair after a request to one of its items. ``Swapped'' means that the order of the two items changes, at cost 1.}\label{tab:trans}
\end{table}

\begin{proof}
The column $\inc$ is \eqref{eq:inc}, and the preference moves one step towards the requested item. A swap exchanges $\al$ and $\ga$ and keeps $\be$. It remains to follow the orders.

\emph{Request to $b$.} If $b$ stays, $m(b)$ goes to the front and the order becomes $m(b)\,m(f)\,f\,b$, which is $n$. If $b$ moves, there are three cases. From $d$ the item $b$ stays behind $f$, since $m(b)$ is behind $f$, and the order becomes $n$. From $o$ it becomes $m(b)\,m(f)\,b\,f$. The front item is now $b$ and its marker comes first, so this is $o$. From $n$ it becomes $m(b)\,b\,m(f)\,f$, which is $d$.

\emph{Request to $f$.} The order of the items does not change. From $d$ both actions give $d$. From $o$ staying gives $o$, and moving gives $m(f)\,f\,m(b)\,b$, which is $d$. From $n$ both actions give $m(f)\,m(b)\,f\,b$, which is $o$.

The start state is $\al d$, and the table leads only to the five states listed.
\end{proof}

\paragraph{The number $u$.} With $\zeta=e^{2\pi i/7}$ we have $u=\zeta+\zeta^{-1}$, and $1+\zeta+\dots+\zeta^6=0$ gives $u^3+u^2-2u-1=0$. Division by $u^3$ gives
\begin{equation}\label{eq:p}
p^3+2p^2-p-1=0,\qquad\text{hence}\qquad (1+p)^2=2+\frac1p=2+u=R ,
\end{equation}
since $p(1+p)^2-2p-1=p^3+2p^2-p-1$.

\paragraph{The potential.} Let $\Phi$ be the sum over all pairs of
\[ \Phi(\al d)=0,\qquad \Phi(\al o)=\Phi(\be n)=\Phi(\ga n)=1+u,\qquad \Phi(\be o)=2+u+p . \]

\begin{lemma}\label{lem:ineq}
Consider a request and one pair that contains the requested item. For each action let $S$ (stay) and $M$ (move) be the access and swap cost of the pair plus the change of its potential minus $R\cdot\inc$.
\begin{enumerate}[label=(\alph*)]
\item On a request to $f$, both $S\le0$ and $M\le0$.
\item On a request to $b$, the values are those of Table \ref{tab:SM}, and $(1-p)S+pM=0$ in every state.
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
state & $S$ & $M$ & $S-M$\\
\midrule
$\al d$ & $0$ & $0$ & $0$\\
$\al o$ & $1-R$ & $3+p-R$ & $-(2+p)$\\
$\be o$ & $-p$ & $1-p$ & $-1$\\
$\be n$, $\ga n$ & $1$ & $1-u$ & $u$\\
\bottomrule
\end{tabular}
\caption{Request to the item $b$ behind: cost plus change of the potential minus $R\cdot\inc$.}\label{tab:SM}
\end{table}

\begin{proof}
(a) There is no cost. By Table \ref{tab:trans} the potential does not increase from $\al d$, $\al o$, $\be o$ and $\be n$, where $\inc=0$. From $\ga n$ both values are $(2+u+p)-(1+u)-R=1+p-(1+p)^2<0$.

(b) The access cost is 1, and a swap costs 1 more. From $\al d$ both values are $1+(1+u)-R=0$. From $\al o$ we get $S=1-R$ and $M=2+(1+p)-R$. From $\be o$ we get $S=1-(1+p)=-p$ and $M=2-(1+p)=1-p$. From $\be n$ and $\ga n$ we get $S=1$ and $M=2-(1+u)=1-u$. The weighted means are
\begin{align*}
\al o:&\quad (1-p)(1-R)+p(3+p-R)=(1+p)^2-R=0,\\
\be o:&\quad -(1-p)p+p(1-p)=0,\\
\be n,\ga n:&\quad (1-p)+p(1-u)=1-pu=0. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:one}]
Consider a request to $x$. Pairs without $x$ have no cost and keep their state. For the pairs with $x$ behind, let $\Sigma_S$ and $\Sigma_M$ be the sums of $S$ and $M$. The items $y$ in front of $x$ in state $n$, $\al o$ and $\be o$ are those counted by $N$, $A$ and $B$, so Table \ref{tab:SM} gives
\[ \Sigma_S-\Sigma_M=uN-(2+p)A-B . \]
The rule moves $x$ exactly if this is at least 0. So it takes an action with the smaller sum, and by Lemma \ref{lem:ineq}(b)
\[ \min(\Sigma_S,\Sigma_M)\le(1-p)\Sigma_S+p\Sigma_M=0 . \]
The pairs with $x$ in front add at most 0 by Lemma \ref{lem:ineq}(a). Hence in every step the cost plus the change of $\Phi$ is at most $R$ times the growth of the sum of the pair optima. Since $\Phi=0$ at the start and $\Phi\ge0$ always, adding over all steps gives cost at most $R\cdot\OPTp\le R\cdot\OPT$ by Lemma \ref{lem:pairs}. Finally, $u^3+u^2-2u-1$ is increasing for $u\ge1$ and positive at $1.24698$, so $u<1.24698$ and $R<3.24698$.
\end{proof}

\begin{remark}
With $p$, $R$ and the values of $\Phi$ as unknowns, the inequalities for $b$ in all five states are equalities at the solution above. This is where the cubic equation, and with it the angle $2\pi/7$, comes from.
\end{remark}

\section{Two markers and one bit per item}\label{sec:two}

\paragraph{The rule.} Every item $z$ owns two markers $m_1(z)$, $m_2(z)$ and a bit. At the start both markers stand directly in front of $z$, and the bit is 1. On a request to $z$ one of the three actions listed in Table \ref{tab:act} for the bit of $z$ is carried out. ``To $m_i$'' means that $z$ moves to the old place of $m_i(z)$. In all six actions $m_1(z)$ goes to the front of the list. The marker $m_2(z)$ goes to the front as well or to the old place of $m_1(z)$. If several objects of $z$ go to one place, their order among each other is irrelevant.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
bit of $z$ & item $z$ & new place of $m_2(z)$ & new bit & weight\\
\midrule
0 & stays & old place of $m_1(z)$ & 1 & $0.1602$\\
0 & to $m_1$ & old place of $m_1(z)$ & 0 & $0.7506$\\
0 & to $m_2$ & old place of $m_1(z)$ & 1 & $0.0892$\\
\midrule
1 & to $m_1$ & front & 0 & $0.0779$\\
1 & to $m_1$ & old place of $m_1(z)$ & 0 & $0.7753$\\
1 & to $m_2$ & front & 0 & $0.1468$\\
\bottomrule
\end{tabular}
\caption{The actions on a request to $z$. The weights are used only in the proof.}\label{tab:act}
\end{table}

The \emph{state} of a pair consists of the order of the six objects of its two items, up to the order among neighbouring objects of the same item, the preference of the pair, and the two bits. Table \ref{tab:phi} gives a number $\Phi(s)\ge0$ for 49 states $s$. The rule chooses the action for which the number of swaps plus the sum of the new values $\Phi$ over all pairs is least, with ties broken in a fixed way. Only the pairs that contain $z$ matter for this choice.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
 & & \multicolumn{4}{c}{$10^4\,\Phi$ for the bits of $a$ and $b$}\\
order & preferred & $0,0$ & $0,1$ & $1,0$ & $1,1$\\
\midrule
$aa_1a_2\,|\,bb_1b_2$ & $a$ & 3 & 0 & 3 & 0 \\
$a_1\,|\,bb_1b_2\,|\,aa_2$ & tie & 22497 & 22494 & 21707 & 21713 \\
$a_1a_2\,|\,bb_1b_2\,|\,a$ & $a$ & 21605 & 21602 & 20003 & 20000 \\
$a_1a_2\,|\,bb_1b_2\,|\,a$ & tie & 21606 & 21610 & -- & -- \\
$a_1\,|\,b_1\,|\,aa_2\,|\,bb_2$ & $a$ & 19106 & 21595 & 19566 & 22028 \\
$a_1\,|\,b_1\,|\,aa_2\,|\,bb_2$ & tie & 37555 & 38048 & 39514 & 40169 \\
$a_1\,|\,b_1b_2\,|\,aa_2\,|\,b$ & $a$ & 21481 & -- & 21968 & -- \\
$a_1\,|\,b_1b_2\,|\,aa_2\,|\,b$ & tie & 38151 & 50121 & 40297 & 44772 \\
$a_1a_2\,|\,b_1\,|\,a\,|\,bb_2$ & $a$ & 19642 & 22118 & 31756 & 33225 \\
$a_1a_2\,|\,b_1\,|\,a\,|\,bb_2$ & tie & 39426 & 40076 & -- & -- \\
$a_1a_2\,|\,b_1b_2\,|\,a\,|\,b$ & $a$ & 22055 & 28080 & 37836 & 55666 \\
$a_1a_2\,|\,b_1b_2\,|\,a\,|\,b$ & tie & 40205 & 41659 & -- & -- \\
$a_1\,|\,b_1\,|\,a_2\,|\,bb_2\,|\,a$ & $a$ & -- & -- & 22887 & 23247 \\
$a_1\,|\,b_1\,|\,a_2\,|\,bb_2\,|\,a$ & tie & -- & -- & 22887 & 23247 \\
$a_1\,|\,b_1b_2\,|\,a_2\,|\,b\,|\,a$ & $a$ & -- & -- & 23241 & -- \\
$a_1\,|\,b_1b_2\,|\,a_2\,|\,b\,|\,a$ & tie & -- & -- & 23241 & 26198 \\
$a_1\,|\,b_1\,|\,a_2\,|\,b_2\,|\,a\,|\,b$ & $a$ & -- & -- & -- & 26515 \\
$a_1\,|\,b_1\,|\,a_2\,|\,b_2\,|\,a\,|\,b$ & tie & -- & -- & -- & 55011 \\
\bottomrule

\end{tabular}
\caption{The 49 states of a pair and the potential. The item of the first object is called $a$, the other one $b$. Here $a_1,a_2$ are the markers of $a$, and $b_1,b_2$ those of $b$. Bars separate groups of neighbouring objects of the same item, whose inner order is irrelevant. A dash marks a combination that does not occur.}\label{tab:phi}
\end{table}

\begin{lemma}\label{lem:two}
\begin{enumerate}[label=(\alph*)]
\item The state of a pair does not change on a request to a third item. On a request to one of its items, the new state, the cost of the pair and $\inc$ depend only on the old state, the requested item and the action.
\item From the start state only the 49 states of Table \ref{tab:phi} are reached.
\item Let $s$ be one of the 49 states and let one of its two items be requested. Let $w_i$, $i=1,2,3$, be the weights of the three actions for the bit of this item, $c_i$ the access and swap cost of the pair and $s_i$ the new state. Then
\[ \sum_{i=1}^3 w_i\bigl(c_i+\Phi(s_i)\bigr)\le\Phi(s)+3.2297\cdot\inc . \]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Each object of the requested item $z$ stays or goes to the front or to an old place of an object of $z$. Within the pair this determines the new order up to the order among neighbouring objects of $z$. The access cost is 1 if the other item is in front, and the swap cost is 1 if the order of the two items changes. The rest follows from Section \ref{sec:model}.

(b) and (c) are finite checks. By (a) one starts with the start state, which is the first row of Table \ref{tab:phi} with both bits 1, and applies the three actions for each of the two items until no new state appears. This gives 49 states and $2\cdot49=98$ inequalities between rational numbers, which are verified in exact arithmetic.
\end{proof}

As an example, take the start state $a\,a_1a_2\,|\,b\,b_1b_2$ with both bits 1 and a request to $b$. Here $\inc=1$ and $\Phi(s)=0$. In all three actions $b$ stays behind $a$, so $c_i=1$. The new order is $b_1b_2\,|\,a\,a_1a_2\,|\,b$ in the first and third action and $b_1\,|\,a\,a_1a_2\,|\,b\,b_2$ in the second, the pair is tied, and the bit of $b$ becomes 0. Now $b$ owns the first object, so $b$ plays the role of $a$ in Table \ref{tab:phi}, and the bits are read as $0,1$. The left side is
\[ 1+(0.0779+0.1468)\cdot2.1610+0.7753\cdot2.2494=3.22953652\le3.2297 . \]

\begin{proof}[Proof of Theorem \ref{thm:two}]
Consider a request to $z$. The weights depend only on the bit of $z$ and not on the pair. So the inequalities of Lemma \ref{lem:two}(c) for the pairs $\{z,y\}$ can be added over all other items $y$. The weights add up to 1 for each value of the bit. Hence the action with the least value of cost plus new potential is at most the weighted mean, and the access cost is the same for all actions, so this is the action chosen by the rule. In every step the cost plus the change of the potential is therefore at most $3.2297$ times the growth of the sum of the pair optima. The potential is 0 at the start and never negative. Adding over all steps gives cost at most $3.2297\cdot\OPTp\le3.2297\cdot\OPT$.
\end{proof}

\section{Formal proof}

Theorems \ref{thm:one} and \ref{thm:two} and the corollary are proved in Lean 4 \cite{lean} with the library Mathlib \cite{mathlib}. The formal statements are as follows. For every finite set of items and every starting list there is an online algorithm, that is, a function from the requests made so far to lists, such that for every request sequence and every offline plan the cost of the algorithm is at most $2+2\cos(2\pi/7)$ times, respectively $3.2297$ times, the cost of the plan. An offline plan is any sequence of lists, and it may rearrange the list before the first request. The algorithms constructed in the proofs are the two rules above. The bound $2+2\cos(2\pi/7)<3.24698$, the lower bound on $\OPT$ by pairs (Lemma \ref{lem:pairs}) and the 98 inequalities of Lemma \ref{lem:two} are part of the formal proof.

Nothing is assumed as an unproved hypothesis, and the proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). Two further formal statements concern the model. The number of pairs that two lists arrange differently is the least number of swaps of neighbouring items that lead from one to the other. And on any list with at least two items no online algorithm has a ratio below 2, so the bounds do not hold for trivial reasons. The lower bound 3 of \cite{reingold} is cited and is not part of the formal proof.

The proofs were checked with Lean 4.36.0-rc1 and Mathlib at revision \texttt{d875a8de}. The folder \texttt{laif/list-update-uniform-swaps} of the repository \url{https://github.com/ssenge/LAIF} contains them, together with programs that check the inequalities of both theorems in exact arithmetic and run both rules on lists.

\section{Scope and open questions}

The theorems concern the uniform cost model with a fixed set of items. Insertions and deletions, which are covered by the bound in \cite{esa}, are not treated. The bounds are upper bounds on the ratios of the two rules. It is open whether the analysis of either rule is tight, and whether a deterministic algorithm with ratio 3 exists.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}\small\setlength{\itemsep}{1pt}
\bibitem{sleator} D. D. Sleator, R. E. Tarjan. Amortized efficiency of list update and paging rules. Communications of the ACM 28(2):202--208, 1985. doi:10.1145/2786.2793.
\bibitem{reingold} N. Reingold, J. Westbrook, D. D. Sleator. Randomized competitive algorithms for the list update problem. Algorithmica 11(1):15--32, 1994. doi:10.1007/BF01294261.
\bibitem{esa} M. Basiak, M. Bienkowski, M. B\"ohm, M. Chrobak, \L. Je\.z, J. Sgall, A. Tatarczuk. A 3.3904-competitive online algorithm for list update with uniform costs. 33rd Annual European Symposium on Algorithms (ESA 2025), LIPIcs 351, 76:1--76:15, 2025. doi:10.4230/LIPIcs.ESA.2025.76. Full version: arXiv:2503.17264.
\bibitem{anderson} E. J. Anderson, K. Hildrum, A. R. Karlin, A. Rasala, M. E. Saks. On list update and work function algorithms. 7th Annual European Symposium on Algorithms (ESA 1999), 289--300, Springer, 1999. doi:10.1007/3-540-48481-7\_26.
\bibitem{lean} L. de Moura, S. Ullrich. The Lean 4 theorem prover and programming language. Automated Deduction (CADE 28), 625--635, Springer, 2021. doi:10.1007/978-3-030-79876-5\_37.
\bibitem{mathlib} The mathlib Community. The Lean mathematical library. 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020), 367--381, 2020. doi:10.1145/3372885.3373824.
\end{thebibliography}
\end{document}